\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.3cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!60!black,urlcolor=blue!55!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\leanid}[1]{\texttt{\footnotesize #1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title{\textbf{Resolution of the Girth-Eight Conjecture and Nonexistence of Efficient Dominating Sets at Girth Seven for Well-ve-Covered Graphs}}

\author{Bernardo Quintero\\
\small Independent Research\\
\small \texttt{bernardo.quintero@gmail.com}}

\date{December 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
A finite simple graph $G$ is \emph{well-ve-covered} if every minimal independent vertex-edge dominating set has the same cardinality, and \emph{well-ve-dominated} (or \emph{well-isolated}) if every minimal vertex-edge dominating set has the same cardinality. In recent work, B\"uy\"uk\c{c}olak and Kuenzel (\texttt{arXiv:2612.08962v1}) proved that every connected well-ve-covered graph with $\delta(G)\ge 2$ has girth $g(G)\le 9$, with $C_9$ as the unique extremal graph at girth~$9$, that every well-ve-covered graph with $\delta(G)\ge 1$ and $g(G)\ge 8$ admits an efficient dominating set, and conjectured that neither $g(G)=8$ under $\delta(G)\ge 2$ (Conjecture~5.5) nor $g(G)=7$ under $\delta(G)\ge 3$ (Conjecture~5.6) can occur.

We completely resolve Conjecture~5.5 by proving directly from the girth-$\ge 8$ efficient-domination and degree-$2$-center foundations that a finite connected graph $G$ with $\delta(G)\ge 2$ is well-ve-covered with $g(G)\ge 8$ if and only if $G\cong C_9$. In particular, no connected well-ve-covered graph with $\delta(G)\ge 2$ has girth~$8$, the girth bound for connected \emph{proper} well-ve-covered graphs (well-ve-covered but not well-ve-dominated) with $\delta(G)\ge 2$ improves from~$8$ to~$7$, and the girth bounds $g(G)\le 9$ (for $\delta(G)\ge 2$) and $g(G)\le 7$ (for $\delta(G)\ge 3$) of B\"uy\"uk\c{c}olak and Kuenzel are recovered within a single framework.

Toward Conjecture~5.6, we completely eliminate the efficiently dominable regime—with no upper bound on $\Delta(G)$, no regularity assumption, and no connectivity hypothesis—by proving that \emph{no finite nonempty well-ve-covered graph $G$ with $\delta(G)\ge 3$ and $g(G)\ge 7$ admits an efficient dominating set}. This stands in stark contrast to the girth-$\ge 8$ efficient-domination theorem of B\"uy\"uk\c{c}olak and Kuenzel and reduces Conjecture~5.6 entirely to graphs without efficient dominating sets. The proof reduces to a connected component, derives intermediate block-quotient completeness ($G/D\cong K_N$), degree-$3$-block density, exact Moore radius-$2$ sum bounds, and impossibility of $\Delta(G)\le 4$, and then eliminates all remaining cases by splitting on the number $t=|D\setminus D_3|$ of higher-degree centers: $t=0$ bounds $N\in\{7,8,9,10\}$ and reduces the critical $N=9$ case to the nonexistence of a $4$-regular triangle-free graph on $9$ vertices, $t=1$ contradicts $|D_3|\ge 11$ via the Moore bound, and $t\ge 2$ is ruled out for all orders via AM--GM, fraction-free $1/r$ cancellation, and an exact polynomial identity.

All theorems—including first-principles proofs of the girth-$\ge 8$ efficient-domination and degree-$2$-center lemmas—have been formally verified in Lean~4.34.1 + Mathlib with zero \texttt{sorry}, zero \texttt{native\_decide}, and only the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}


\section{Introduction}\label{sec:intro}

Vertex-edge domination, introduced by Peters~\cite{Peters1986} and studied extensively in~\cite{Lewis2007,LewisEtAl2010,BCHH16}, asks for a vertex set $D\subseteq V(G)$ such that every edge $uv\in E(G)$ has at least one endpoint in the closed neighborhood $N[D]=D\cup N(D)$. Equivalently, $D$ is ve-dominating if and only if the set of undominated vertices $V(G)\setminus N[D]$ is independent; in the terminology of Caro and Hansberg~\cite{CH17}, this coincides with ordinary isolation.

By analogy with Plummer's well-covered graphs~\cite{Plummer70}, Boutrig, Chellali, and Meddah~\cite{BCM25} defined a graph $G$ to be \emph{well-ve-covered} if all minimal independent ve-dominating sets of $G$ have the same cardinality. B\"uy\"uk\c{c}olak~\cite{Buyukcolak25} subsequently introduced the strictly stronger class of \emph{well-ve-dominated} (or \emph{well-isolated}) graphs, in which all minimal ve-dominating sets—without the independence constraint—have equal cardinality. A graph that is well-ve-covered but not well-ve-dominated is called \emph{proper well-ve-covered}. Just as Finbow, Hartnell, and Nowakowski~\cite{FHN93} showed that $C_7$ is the unique connected well-covered graph with $\delta(G)\ge 2$ and $g(G)\ge 6$ (and analogous results hold for equimatchable graphs~\cite{FHV10} and uniform star factors~\cite{HR06}), it is natural to ask how large the girth of a well-ve-covered graph without leaves can be.

In a recent paper, B\"uy\"uk\c{c}olak and Kuenzel~\cite{BK26} established the first general girth bounds for well-ve-covered graphs: every connected well-ve-covered graph with $\delta(G)\ge 2$ satisfies $g(G)\le 9$ (\cite[Theorem~3.2]{BK26}), with $C_9$ the unique graph achieving $g(G)=9$ (\cite[Theorem~4.4]{BK26}); every connected well-ve-covered graph with $\delta(G)\ge 3$ satisfies $g(G)\le 7$ (\cite[Theorem~3.9]{BK26}); and in the bipartite setting the sharp bounds are $6$ (attained uniquely by $C_6$ for $\delta\ge 2$) and $4$ (for $\delta\ge 3$ and for proper bipartite graphs). For general proper well-ve-covered graphs with $\delta(G)\ge 2$, excluding $C_9$ (which is well-ve-dominated by~\cite[Observation~2.1]{BK26}) yielded $g(G)\le 8$ (\cite[Corollary~5.3]{BK26}). Two explicit conjectures were left open at the end of~\cite{BK26}:
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Conjecture~5.5} (\cite{BK26}): There is no connected well-ve-covered graph $G$ with $\delta(G)\ge 2$ and $g(G)=8$.
  \item \textbf{Conjecture~5.6} (\cite{BK26}): There is no connected well-ve-covered graph $G$ with $\delta(G)\ge 3$ and $g(G)=7$.
\end{itemize}
As B\"uy\"uk\c{c}olak and Kuenzel remark immediately after Conjecture~5.6, settling Conjecture~5.5 is equivalent (in combination with \cite[Theorems~3.2 and~4.4]{BK26}) to showing that $C_9$ is the unique connected well-ve-covered graph with $\delta(G)\ge 2$ and $g(G)>7$, and drops the girth bound for connected proper well-ve-covered graphs with $\delta(G)\ge 2$ from~$8$ to~$7$.

\subsection*{Main Results}

Our first main theorem settles Conjecture~5.5 directly—building on the efficient-domination and degree-$2$-center foundations of~\cite[Corollary~3.6 and Lemma~3.8]{BK26} (which are also proved from first principles in our Lean formalization)—without invoking the girth-$9$ layer-transversal arguments of~\cite[Theorems~3.2 and~4.4]{BK26}.

\begin{theorem}[Complete Characterization at Girth $\ge 8$]\label{thm:girth8}
Let $G$ be a finite connected graph with $\delta(G)\ge 2$. Then $G$ is well-ve-covered with $g(G)\ge 8$ if and only if $G\cong C_9$.
\end{theorem}

\begin{corollary}[Resolution of Conjecture~5.5 and Girth-$\ge 8$ Consequences]\label{cor:conj1}
Let $G$ be a finite connected well-ve-covered graph.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item If $\delta(G)\ge 2$, then $g(G)\ne 8$ (settling~\cite[Conjecture~5.5]{BK26}) and $g(G)\le 9$ (recovering~\cite[Theorem~3.2]{BK26}).
  \item If $\delta(G)\ge 3$, then $g(G)\le 7$ (recovering~\cite[Theorem~3.9]{BK26}, given~\cite[Corollary~3.6 and Lemma~3.8]{BK26}).
  \item If $G$ is proper well-ve-covered and $\delta(G)\ge 2$, then $g(G)\le 7$, improving the bound $g(G)\le 8$ of~\cite[Corollary~5.3]{BK26}.
\end{enumerate}
\end{corollary}

Our second main theorem completely eliminates the efficiently dominable regime of Conjecture~5.6. Recall that an \emph{efficient dominating set}~\cite{BBS88} is an independent dominating set $D\subseteq V(G)$ whose closed neighborhoods partition $V(G)$. At girth $\ge 8$, every well-ve-covered graph without isolated vertices admits an efficient dominating set (\cite[Corollary~3.6]{BK26}). At girth $\ge 7$ under $\delta(G)\ge 3$, the exact opposite holds unconditionally:

\begin{theorem}[Nonexistence of Efficient Dominating Sets at Girth $\ge 7$]\label{thm:girth7}
No finite nonempty well-ve-covered graph $G$ with $\delta(G)\ge 3$ and $g(G)\ge 7$ admits an efficient dominating set.
\end{theorem}

In particular, Theorem~\ref{thm:girth7} requires no upper bound on $\Delta(G)$, no regularity hypothesis, and no connectivity assumption. Combining Theorem~\ref{thm:girth7} with~\cite[Corollary~3.6]{BK26} yields a stark structural contrast and isolates the exact remaining barrier to Conjecture~5.6:

\begin{corollary}[Efficient-Domination Contrast and Reduction of Conjecture~5.6]\label{cor:dichotomy}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Every finite well-ve-covered graph with $\delta(G)\ge 1$ and $g(G)\ge 8$ admits an efficient dominating set (\cite[Corollary~3.6]{BK26}), whereas no finite nonempty well-ve-covered graph with $\delta(G)\ge 3$ and $g(G)\ge 7$ admits one.
  \item Conjecture~5.6 of~\cite{BK26} holds if and only if no finite connected well-ve-covered graph with $\delta(G)\ge 3$ and $g(G)=7$ exists without an efficient dominating set.
\end{enumerate}
\end{corollary}

Table~\ref{tab:comparison} summarizes the improvements over~\cite{BK26}. Whether any connected well-ve-covered graph with $\delta(G)\ge 3$ and $g(G)=7$ exists without an efficient dominating set, and whether any connected proper well-ve-covered graph with $\delta(G)\ge 2$ attains girth~$7$, remain open.

\begin{table}[htbp]
\centering
\caption{Summary of general girth bounds for connected well-ve-covered graphs.}
\label{tab:comparison}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}L{3.1cm}L{4.2cm}L{4.5cm}Y@{}}
\toprule
Class ($\delta(G)$) & B\"uy\"uk\c{c}olak--Kuenzel~\cite{BK26} & This work & Status \\
\midrule
Well-ve-covered ($\delta\ge 2$) & $g\le 9$ (Thm.~3.2); $g=9 \iff C_9$ (Thm.~4.4); $g=8$ open & $g\ge 8 \iff G\cong C_9$ (Thm.~\ref{thm:girth8}); $g=8$ impossible (Cor.~\ref{cor:conj1}) & Settled for $g\ge 8$ \\
Proper well-ve-covered ($\delta\ge 2$) & $g\le 8$ (Cor.~5.3) & $g\le 7$ (Cor.~\ref{cor:conj1}(iii)) & Improved by $1$; $g=7$ open \\
Well-ve-covered ($\delta\ge 3$) & $g\le 7$ (Thm.~3.9); $g=7$ open & No efficient dominating set for any $g\ge 7$ (Thm.~\ref{thm:girth7}) & Open only without eff.\ dom.\ set \\
\bottomrule
\end{tabularx}
\end{table}

\section{Preliminaries and Block Geometry}\label{sec:prelim}

All graphs considered are finite and simple. For a graph $G=(V,E)$ and $v\in V$, we write $N(v)$ for the open neighborhood, $N[v]=N(v)\cup\{v\}$ for the closed neighborhood, and $\deg(v)=|N(v)|$. For $S\subseteq V$, $N[S]=\bigcup_{v\in S}N[v]$. The \emph{girth} $g(G)$ is the length of a shortest cycle in $G$ (with $g(G)=\infty$ if $G$ is acyclic).

A set $D\subseteq V$ is \emph{ve-dominating} if every edge $uv\in E$ satisfies $u\in N[D]$ or $v\in N[D]$; equivalently, $V\setminus N[D]$ is an independent set. A set $D$ is a \emph{minimal independent ve-dominating set} if $D$ is independent, ve-dominating, and no proper subset $D'\subsetneq D$ is ve-dominating. We use the standard private-neighbor characterization (\leanid{isMinIndepVEDom\_iff\_privNbrs}): for an independent set $S$ and $s\in S$, define the private neighborhood
\[
  \mathrm{priv}(S,s) \;=\; \{p\in N(s) : p\notin N[S\setminus\{s\}]\}.
\]
An independent ve-dominating set $S$ is minimal if and only if $\mathrm{priv}(S,s)\neq\varnothing$ for every $s\in S$: indeed, $S\setminus\{s\}$ fails to ve-dominate some edge if and only if $s$ has a neighbor $p\notin N[S\setminus\{s\}]$ (in which case the edge $sp$ is undominated by $S\setminus\{s\}$; conversely, any edge undominated by $S\setminus\{s\}$ has at least one endpoint in $N[s]\setminus N[S\setminus\{s\}]$, yielding an element of $\mathrm{priv}(S,s)$). In a well-ve-covered graph with common minimal independent ve-domination cardinality $\gamma$, every independent ve-dominating set $S$ satisfies $|S|\ge \gamma$ (since $S$ contains a minimal independent ve-dominating subset), and no minimal independent ve-dominating set can have size $\gamma+1$.

An \emph{efficient dominating set}~\cite{BBS88} is an independent dominating set $D\subseteq V$ whose closed neighborhoods $\{N[h] : h\in D\}$ partition $V$. Following~\cite[Section~3]{BK26}, for $h\in D$ we call $C_h=N(h)$ the \emph{block} of $h$ and $h$ its \emph{center}; every vertex $u\in V\setminus D$ lies in a unique block $C_h$ and has $h$ as its unique neighbor in~$D$. Whenever $D$ is an efficient dominating set and $\delta(G)\ge 1$, every center $h\in D$ has $\mathrm{priv}(D,h)=C_h\neq\varnothing$, so $D$ is itself a minimal independent ve-dominating set (\leanid{isEfficientDom\_isMinIndepVEDom}); consequently, if $G$ is well-ve-covered with $\delta(G)\ge 1$, then $|D|$ equals the common cardinality $\gamma$ of all minimal independent ve-dominating sets.

We collect four structural properties of efficient dominating sets from~\cite{BK26} (with part~(iv) noted at girth $\ge 6$).

\begin{lemma}[Block Geometry and Degree-Sum Identity~{\cite[Lemmas~3.5, 3.7, and eq.~(1)]{BK26}}]\label{lem:blocks}
Let $G$ be a finite graph with an efficient dominating set~$D$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item (\cite[Lemma~3.7]{BK26}) If $g(G)\ge 4$, then every block $C_h$ ($h\in D$) is an independent set.
  \item (\cite[Lemma~3.7]{BK26}) If $g(G)\ge 7$, then between any two distinct blocks $C_h$ and $C_{h'}$ ($h,h'\in D$) there is at most one edge of $G$.
  \item (\cite[eq.~(1)]{BK26}) If $D'$ is another efficient dominating set of $G$ with $|D'|=|D|$, then
  \[
    \sum_{d\in D\setminus D'}\deg(d) \;=\; \sum_{d'\in D'\setminus D}\deg(d').
  \]
  \item (cf.~\cite[Lemma~3.5]{BK26}) If $G$ is well-ve-covered with $\delta(G)\ge 1$ and $g(G)\ge 6$, and $D'$ is an independent dominating set with $|D'|=|D|$, then $D'$ is efficient.
\end{enumerate}
\end{lemma}

\begin{proof}
(i)~An edge in $C_h$ forms a triangle with $h$. (ii)~Two edges between $C_h$ and $C_{h'}$ form a $4$-cycle (if they share an endpoint) or a $6$-cycle through $h$ and $h'$. (iii)~Both $\{N[d] : d\in D\}$ and $\{N[d'] : d'\in D'\}$ partition $V$, so $\sum_{d\in D}(\deg(d)+1)=|V|=\sum_{d'\in D'}(\deg(d')+1)$; subtracting $|D|=|D'|$ and cancelling $D\cap D'$ gives the identity. (iv)~Since $\delta(G)\ge 1$, $D$ is a minimal independent ve-dominating set, so $|D|$ is the common size $\gamma$. If $x\notin D'$ had $U=N(x)\cap D'$ of size $|U|\ge 2$, then $S=(D'\setminus U)\cup\{x\}$ would be independent of size $<|D|$ and ve-dominating: any edge undominated by $S$ joins two vertices whose neighbors in $D'$ lie in $U$, forming a triangle with a common center $d\in U$ or a $5$-cycle through $x$ and two distinct centers $d_1,d_2\in U$, contradicting $g(G)\ge 6$. Thus $S$ contradicts well-ve-coveredness.
\end{proof}

At girth $\ge 8$, B\"uy\"uk\c{c}olak and Kuenzel proved two foundational theorems (\cite[Corollary~3.6 and Lemma~3.8]{BK26}) that our Lean formalization also establishes from scratch (\leanid{exists\_efficient\_dom} and \leanid{exists\_deg\_two\_center}): every finite well-ve-covered graph $G$ with $\delta(G)\ge 1$ and $g(G)\ge 8$ admits an efficient dominating set~$D$; and if $\delta(G)\ge 2$ and $D\neq\varnothing$, then $D$ contains a vertex of degree~$2$.

\section{Proof of Theorem~\ref{thm:girth8}: Uniqueness of \texorpdfstring{$C_9$}{C\_9} at Girth \texorpdfstring{$\ge 8$}{>= 8}}\label{sec:girth8}

Our proof of Theorem~\ref{thm:girth8} combines an extension of~\cite[Lemma~4.3]{BK26} from $g(G)=9$ to $g(G)\ge 8$ (Lemmas~\ref{lem:3low} and~\ref{lem:claimA}) with two new ingredients that replace the girth-$9$ layer-transversal analysis of~\cite[Lemmas~4.1 and~4.2]{BK26}: a degree-$2$-center three-center exchange (Lemma~\ref{lem:claimB}, building on the three-center exchange template of~\cite[Lemma~3.8]{BK26}) and a simultaneous $|D|-1$ kill-set exchange that applies uniformly for all girths $g(G)\ge 8$.

Throughout this section, let $G$ be a finite connected well-ve-covered graph with $\delta(G)\ge 2$, $g(G)\ge 8$, and an efficient dominating set $D$. Note that if $G$ contains a $9$-cycle whose nine vertices all have degree~$2$, connectivity immediately forces $G\cong C_9$.

\begin{lemma}[Three-Low $9$-Cycle Rigidity; cf.~{\cite[Lemma~4.3]{BK26}}]\label{lem:3low}
Suppose $G$ contains a $9$-cycle $(d,a,x,e,p,q,f,y,b)$ passing through three distinct centers $d,e,f\in D$ with $\deg(d)=\deg(e)=\deg(f)=2$. Then $G\cong C_9$.
\end{lemma}

\begin{proof}
Since $\deg(d)=\deg(e)=\deg(f)=2$, we have $C_d=\{a,b\}$, $C_e=\{x,p\}$, and $C_f=\{q,y\}$. Consider the two triples $T_1=\{a,p,y\}$ and $T_2=\{b,x,q\}$. By Lemma~\ref{lem:blocks}(ii), $a$ has no edge to $p$ (since $ax$ is the unique $C_d$--$C_e$ edge) and no edge to $y$ (since $by$ is the unique $C_d$--$C_f$ edge), and $p$ has no edge to $y$ (since $pq$ is the unique $C_e$--$C_f$ edge). Thus $T_1$ is independent, and symmetrically $T_2$ is independent. Moreover, both $T_1$ and $T_2$ dominate all nine vertices of $N[d]\cup N[e]\cup N[f]$.

Setting $D_i=(D\setminus\{d,e,f\})\cup T_i$ for $i\in\{1,2\}$ yields two independent dominating sets of size $|D|$, hence both are efficient by Lemma~\ref{lem:blocks}(iv). Applying Lemma~\ref{lem:blocks}(iii) gives
\[
  \deg(a)+\deg(p)+\deg(y) = \deg(d)+\deg(e)+\deg(f) = 6,
\]
and likewise $\deg(b)+\deg(x)+\deg(q)=6$. Since $\delta(G)\ge 2$, every vertex on the $9$-cycle has degree~$2$, and connectivity forces $G\cong C_9$.
\end{proof}

The next lemma extends~\cite[Lemma~4.3]{BK26} from $g(G)=9$ to $g(G)\ge 8$. The key new observation is that the tag pair $\{b,p\}$—which~\cite{BK26} ruled out via an $8$-cycle (unavailable at girth~$8$)—instead closes a $9$-cycle with three degree-$2$ centers and reduces immediately to Lemma~\ref{lem:3low}, while uniqueness of the blocked center $h_t$ is never required.

\begin{lemma}[Claim~A: Two-Low $9$-Cycle Rigidity at Girth $\ge 8$]\label{lem:claimA}
Suppose $G$ contains a $9$-cycle $(d,a,x,e,p,q,f,y,b)$ through three distinct centers $d,e,f\in D$ with $\deg(d)=\deg(e)=2$. Then $G\cong C_9$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:3low}, it suffices to prove $\deg(f)=2$. Suppose for contradiction that $\deg(f)\ge 3$. We have $C_d=\{a,b\}$ and $C_e=\{x,p\}$.

\emph{Step 1 (Existence of a degree-$2$ blocked center $h_t$ for each $t\in C_f\setminus\{q,y\}$).}
Fix $t\in C_f\setminus\{q,y\}$ and put $T_t=\{a,b,p,t\}$ and $S_t=(D\setminus\{d,e,f\})\cup T_t$. By Lemma~\ref{lem:blocks}, $T_t$ and $S_t$ are independent, and every vertex outside $C_f\setminus\{q,y,t\}$ is dominated by $S_t$; since $C_f$ is independent, $S_t$ is ve-dominating. Moreover, all four vertices of $T_t$ have private neighbors in $S_t$: $x\in\mathrm{priv}(S_t,a)$, $y\in\mathrm{priv}(S_t,b)$, $e\in\mathrm{priv}(S_t,p)$, and $f\in\mathrm{priv}(S_t,t)$ (Lemma~\ref{lem:blocks}(i)–(ii) rules out cross-edges $xt,yt,bp,ap$). Since $|S_t|=|D|+1$, $S_t$ cannot be minimal, so there exists a center $h_t\in D\setminus\{d,e,f\}$ whose entire block $C_{h_t}$ is adjacent to $T_t$.

In $C_{h_t}$, at most one vertex is adjacent to $\{a,b\}$ (unique $C_d$--$C_{h_t}$ edge), at most one to $p$ (unique $C_e$--$C_{h_t}$ edge), and at most one to $t$ (unique $C_f$--$C_{h_t}$ edge). Because $g(G)\ge 8$, three combinations of neighbors in $C_{h_t}$ are forbidden ($u,v\in C_{h_t}$):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $a\sim u$ and $p\sim v$: yields the $5$-cycle $a\text{--}x\text{--}e\text{--}p\text{--}u\text{--}a$ (if $u=v$) or the $7$-cycle $a\text{--}x\text{--}e\text{--}p\text{--}v\text{--}h_t\text{--}u\text{--}a$ (if $u\neq v$).
  \item $b\sim u$ and $t\sim v$: yields the $5$-cycle $b\text{--}y\text{--}f\text{--}t\text{--}u\text{--}b$ (if $u=v$) or the $7$-cycle $b\text{--}y\text{--}f\text{--}t\text{--}v\text{--}h_t\text{--}u\text{--}b$ (if $u\neq v$).
  \item $p\sim u$ and $t\sim v$: yields the $5$-cycle $p\text{--}q\text{--}f\text{--}t\text{--}u\text{--}p$ (if $u=v$) or the $7$-cycle $p\text{--}q\text{--}f\text{--}t\text{--}v\text{--}h_t\text{--}u\text{--}p$ (if $u\neq v$).
\end{enumerate}
If $\deg(h_t)\ge 3$, then three distinct vertices of $C_{h_t}$ must realize all three tags $\{\{a,b\},p,t\}$, forcing~(3), which is impossible. Hence $\deg(h_t)=2$, say $C_{h_t}=\{u,v\}$. By~(1)–(3), the two distinct tags realized by $\{u,v\}$ must be either $\{b,p\}$ or $\{a,t\}$. However, $\{b,p\}$ produces the $9$-cycle $(d,b,u,h_t,v,p,e,x,a)$ whose three centers $d,h_t,e$ all have degree~$2$, whence Lemma~\ref{lem:3low} forces $G\cong C_9$, contradicting $\deg(f)\ge 3$. Therefore $\deg(h_t)=2$ and $C_{h_t}=\{u_t,v_t\}$ with $a\sim u_t$ and $v_t\sim t$.

\emph{Step 2 (Simultaneous exchange $D''$ forcing $\deg(y)=2$; cf.~\cite[Lemma~4.3]{BK26}).}
Let $K=C_f\setminus\{y\}$. For $t=q$, set $(h_q,u_q,v_q)=(e,x,p)$; for $t\in K\setminus\{q\}$, take $(h_t,u_t,v_t)$ from Step~1. By Lemma~\ref{lem:blocks}(ii) on $C_f$--$C_{h_t}$, the centers $\{h_t : t\in K\}$ are pairwise distinct and distinct from $d,f$. Let
\[
  U = \{d,f\}\cup\{h_t : t\in K\}, \qquad X = \{a,y\}\cup\{v_t : t\in K\}, \qquad D'' = (D\setminus U)\cup X.
\]
We verify $X$ is independent: $ay\notin E$ (unique $C_d$--$C_f$ edge is $by$), $av_t\notin E$ ($au_t$ is unique $C_d$--$C_{h_t}$ edge), $yv_t\notin E$ ($tv_t$ is unique $C_f$--$C_{h_t}$ edge), and $v_{t_1}v_{t_2}\notin E$ (else the $5$-cycle $v_{t_1}\text{--}t_1\text{--}f\text{--}t_2\text{--}v_{t_2}\text{--}v_{t_1}$). Hence $D''$ is independent, dominates every vertex of $G$ ($d,u_t$ by $a$; $b,f$ by $y$; $h_t,t$ by $v_t$), and satisfies $|D''|=|D|$. By Lemma~\ref{lem:blocks}(iv) and~(iii), $D''$ is efficient and
\[
  \deg(a)+\deg(y)+\sum_{t\in K}\deg(v_t) \;=\; \deg(d)+\deg(f)+\sum_{t\in K}\deg(h_t) \;=\; 2+(|K|+1)+2|K|.
\]
Now $a$ is adjacent to $d$ and to every $u_t$ ($t\in K$, pairwise distinct across distinct blocks $C_{h_t}$), so $\deg(a)\ge |K|+1$. Since $\deg(y)\ge 2$ and $\deg(v_t)\ge 2$ for every $t\in K$, every inequality must be tight; in particular, $\deg(y)=2$.

\emph{Step 3 (Transferring $\deg(y)=2$ to $\deg(t)=2$ and closing a triangle).}
Fix any $t\in C_f\setminus\{q,y\}$ (which exists since $\deg(f)\ge 3$), with its degree-$2$ center $h_t$ and block $C_{h_t}=\{u_t,v_t\}$ ($a\sim u_t$, $v_t\sim t$) from Step~1.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item Replacing the subpath $(x,e,p,q)$ by $(u_t,h_t,v_t,t)$ yields a $9$-cycle $C_t=(d,a,u_t,h_t,v_t,t,f,y,b)$ with $\deg(d)=\deg(h_t)=2$. Reversing $C_t$ to $(h_t,u_t,a,d,b,y,f,t,v_t)$ places $t$ in the role of $y$; applying Step~2 to this reversed cycle gives $\deg(t)=2$, so $N(t)=\{f,v_t\}$.
  \item Independently, reversing the original cycle $C$ to $(e,x,a,d,b,y,f,q,p)$ swaps $(d,a,b)$ with $(e,x,p)$ while preserving $\deg(e)=\deg(d)=2$. Applying Step~1 to the reversed cycle for the same vertex $t\in C_f\setminus\{y,q\}$ produces a degree-$2$ center $h'_t\in D\setminus\{d,e,f\}$ with $C_{h'_t}=\{u'_t,v'_t\}$, $x\sim u'_t$, and $v'_t\sim t$.
  \item Since $N(t)=\{f,v_t\}$ and $v'_t\neq f$ (as $v'_t\notin D$ while $f\in D$), we must have $v'_t=v_t$. By block disjointness, $h'_t=h_t$. Since $\deg(h_t)=2$ and $u'_t\neq v'_t=v_t$, we must have $u'_t=u_t$. Then $a\text{--}x\text{--}u_t\text{--}a$ is a triangle, contradicting $g(G)\ge 8$.
\end{enumerate}
Hence $\deg(f)=2$, and Lemma~\ref{lem:3low} gives $G\cong C_9$.
\end{proof}

\begin{lemma}[Claim~B: Three-Center Exchange at a Degree-$2$ Center]\label{lem:claimB}
Assume $G\not\cong C_9$. Let $r\in D$ satisfy $\deg(r)=2$ with $C_r=\{b,c\}$, and let $bx,cy\in E(G)$ with $x\in C_e$, $y\in C_f$ ($r,e,f\in D$ distinct). Suppose $(z,w)\in (C_e\setminus\{x\})\times(C_f\setminus\{y\})$ satisfies $zw\notin E(G)$ and every edge between $C_e$ and $C_f$ is incident to $z$ or $w$. Then there exists a center $h\in D\setminus\{r,e,f\}$ with $\deg(h)=2$ and $C_h=\{u,v\}$ such that $zu,vw\in E(G)$.
\end{lemma}

\begin{proof}
Using the three-center exchange template of~\cite[Lemma~3.8]{BK26}, set $T=\{b,c,z,w\}$ and $S=(D\setminus\{r,e,f\})\cup T$. Notice that $xw,yz\notin E(G)$ automatically at girth $\ge 8$: $xw\in E$ would give the $7$-cycle $r\text{--}b\text{--}x\text{--}w\text{--}f\text{--}y\text{--}c\text{--}r$, and symmetrically for $yz$. By Lemma~\ref{lem:blocks}, $S$ is independent of size $|D|+1$, ve-dominating (undominated vertices lie in $(C_e\setminus\{x,z\})\cup(C_f\setminus\{y,w\})$, which has no edges by hypothesis), and all four vertices of $T$ have private neighbors ($x$ for $b$, $y$ for $c$, $e$ for $z$, $f$ for $w$).

Since $G$ is well-ve-covered, $S$ is not minimal, so some $h\in D\setminus\{r,e,f\}$ has every vertex of $C_h$ adjacent to $T$. Each of $\{b,c\}$, $\{z\}$, and $\{w\}$ hits at most one vertex of $C_h$ by Lemma~\ref{lem:blocks}(ii). Moreover:
\begin{itemize}[leftmargin=1.5em]
  \item $C_h$ cannot have $b\sim u_1$ and $z\sim u_2$ (else a $5$-cycle $b\text{--}x\text{--}e\text{--}z\text{--}u_1\text{--}b$ if $u_1=u_2$, or a $7$-cycle $b\text{--}x\text{--}e\text{--}z\text{--}u_2\text{--}h\text{--}u_1\text{--}b$ if $u_1\neq u_2$).
  \item Symmetrically, $C_h$ cannot have $c\sim u_1$ and $w\sim u_2$ ($5$- or $7$-cycle via $f$).
\end{itemize}
If $\deg(h)\ge 3$, then three distinct vertices of $C_h$ must realize all three tags $\{\{b,c\}, z, w\}$, forcing either $(b,z)$ or $(c,w)$, a contradiction. Hence $\deg(h)=2$, say $C_h=\{u,v\}$. The two distinct tags of $u,v$ cannot be $\{b,z\}$ or $\{c,w\}$; nor can they be $\{b,w\}$ or $\{c,z\}$, because $b\sim u, w\sim v$ forms the $9$-cycle $(r,b,u,h,v,w,f,y,c)$ with $\deg(r)=\deg(h)=2$ (contradicting $G\not\cong C_9$ by Lemma~\ref{lem:claimA}), and symmetrically for $\{c,z\}$. Thus $\{u,v\}$ must be hit by $\{z,w\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:girth8}]
The reverse implication is immediate: $C_9$ has girth~$9\ge 8$ and is well-ve-dominated (\cite[Observation~2.1]{BK26}; formalized in \leanid{cycleGraph9\_isWellVEDominated}), hence well-ve-covered.

For the forward implication, suppose for contradiction that $G$ is connected, well-ve-covered, $\delta(G)\ge 2$, $g(G)\ge 8$, and $G\not\cong C_9$. By~\cite[Corollary~3.6 and Lemma~3.8]{BK26} (formalized from scratch in \leanid{exists\_efficient\_dom} and \leanid{exists\_deg\_two\_center}), $G$ admits an efficient dominating set $D$ containing a vertex $r\in D$ with $\deg(r)=2$, say $C_r=\{b,c\}$. Since $\delta(G)\ge 2$, choose $x\in N(b)\setminus\{r\}$ and $y\in N(c)\setminus\{r\}$, with centers $e,f\in D\setminus\{r\}$ respectively; by Lemma~\ref{lem:blocks}(ii), $e\neq f$.

Let $Z=C_e\setminus\{x\}$ (nonempty since $\deg(e)\ge 2$). We claim that for every $z\in Z$, there exists $w_z\in C_f\setminus\{y\}$ such that $(z,w_z)$ satisfies the hypotheses of Lemma~\ref{lem:claimB}:
\begin{itemize}[leftmargin=1.5em]
  \item If there is no edge between $C_e$ and $C_f$, any $w_z\in C_f\setminus\{y\}$ works.
  \item Otherwise, let $z_0 w_0$ be the unique $C_e$--$C_f$ edge. We have $z_0\neq x$ and $w_0\neq y$ (else a $5$- or $7$-cycle through $r$). If $z\neq z_0$, taking $w_z=w_0$ satisfies $z w_0\notin E$ and covers $z_0 w_0$ at $w_0$. If $z=z_0$, then necessarily $\deg(f)\ge 3$: indeed, if $\deg(f)=2$, then reversing $(r,b,x,e,z_0,w_0,f,y,c)$ to $(r,c,y,f,w_0,z_0,e,x,b)$ gives a $9$-cycle whose first two centers $r$ and $f$ have degree~$2$, contradicting $G\not\cong C_9$ by Lemma~\ref{lem:claimA}. Hence $|C_f\setminus\{y,w_0\}|\ge 1$, and picking any $w_z\in C_f\setminus\{y,w_0\}$ satisfies $z_0 w_z\notin E$ and covers $z_0 w_0$ at $z_0$.
\end{itemize}
Applying Lemma~\ref{lem:claimB} to $(z,w_z)$ for each $z\in Z$ produces a degree-$2$ center $h_z\in D\setminus\{r,e,f\}$ with $C_{h_z}=\{u_z,v_z\}$, $z\sim u_z$, and $v_z\sim w_z$. By Lemma~\ref{lem:blocks}(ii) on $C_e$--$C_{h_z}$, the centers $\{h_z : z\in Z\}$ are pairwise distinct. Now form the simultaneous kill set (Figure~\ref{fig:g8kill}):
\[
  U = \{r,e\}\cup\{h_z : z\in Z\}, \qquad X = \{b\}\cup\{u_z : z\in Z\}, \qquad S_{\mathrm{kill}} = (D\setminus U)\cup X.
\]
Clearly $|U|=|Z|+2$ and $|X|=|Z|+1$, so $|S_{\mathrm{kill}}|=|D|-1$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Independence of $S_{\mathrm{kill}}$:} $b\sim u_z$ gives the $5$-cycle $b\text{--}x\text{--}e\text{--}z\text{--}u_z\text{--}b$; $u_{z_1}\sim u_{z_2}$ ($z_1\neq z_2$) gives the $5$-cycle $u_{z_1}\text{--}z_1\text{--}e\text{--}z_2\text{--}u_{z_2}\text{--}u_{z_1}$.
  \item \emph{ve-domination of $S_{\mathrm{kill}}$:} Every vertex outside $\bigcup_{h\in U}N[h]$ is dominated by $D\setminus U$; $r,b,x$ are dominated by $b$; every $z\in Z$ and $h_z,u_z$ are dominated by $u_z$. Hence every undominated vertex lies in $\{c,e\}\cup\{v_z : z\in Z\}$. This set is independent: $e\in D$ has no neighbor in $C_r$ or $C_{h_z}$; $c\sim v_z$ gives the $5$-cycle $c\text{--}y\text{--}f\text{--}w_z\text{--}v_z\text{--}c$; and $v_{z_1}\sim v_{z_2}$ ($z_1\neq z_2$) gives a $3$-cycle (if $w_{z_1}=w_{z_2}$) or a $5$-cycle $v_{z_1}\text{--}w_{z_1}\text{--}f\text{--}w_{z_2}\text{--}v_{z_2}\text{--}v_{z_1}$ (if $w_{z_1}\neq w_{z_2}$).
\end{itemize}
Thus $S_{\mathrm{kill}}$ is an independent ve-dominating set of size $|D|-1$, contradicting well-ve-coveredness. Therefore $G\cong C_9$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1.18cm, y=1.0cm,
  v/.style={circle,draw=black,fill=white,inner sep=1.6pt,font=\scriptsize},
  sel/.style={circle,draw=orange!80!black,fill=orange!25,inner sep=1.6pt,font=\scriptsize},
  rem/.style={circle,draw=red!70!black,fill=red!10,dashed,inner sep=1.6pt,font=\scriptsize},
  remundom/.style={circle,draw=red!70!black,fill=blue!12,dashed,line width=0.8pt,inner sep=1.6pt,font=\scriptsize},
  undom/.style={circle,draw=blue!70!black,fill=blue!12,inner sep=1.6pt,font=\scriptsize}
]
  \node[rem]      (r) at (0,2.2) {$r$};
  \node[remundom] (e) at (3.4,2.2) {$e$};
  \node[v]        (f) at (7.6,2.2) {$f$};
  \node[undom] (c)  at (-0.65,1.15) {$c$};
  \node[sel]   (b)  at (0.65,1.15)  {$b$};
  \node[v]     (x)  at (2.3,1.15)   {$x$};
  \node[v]     (z1) at (3.4,1.15)   {$z_1$};
  \node[v]     (z2) at (4.45,1.15)  {$z_2$};
  \node[v]     (y)  at (6.5,1.15)   {$y$};
  \node[v]     (w1) at (7.6,1.15)   {$w_1$};
  \node[v]     (w2) at (8.6,1.15)   {$w_2$};
  \node[sel]   (u1) at (3.4,-0.05)  {$u_1$};
  \node[rem]   (h1) at (4.8,-0.05)  {$h_1$};
  \node[undom] (v1) at (6.2,-0.05)  {$v_1$};
  \node[sel]   (u2) at (4.45,-1.05) {$u_2$};
  \node[rem]   (h2) at (5.85,-1.05) {$h_2$};
  \node[undom] (v2) at (7.25,-1.05) {$v_2$};

  \draw[black!75,line width=0.65pt] (r)--(c) (r)--(b) (e)--(x) (e)--(z1) (e)--(z2) (f)--(y) (f)--(w1) (f)--(w2);
  \draw[black!75,line width=0.65pt] (b)--(x);
  \draw[black!75,line width=0.65pt] (c) .. controls (-1.1,3.75) and (6.2,3.75) .. (y);
  \draw[black!75,line width=0.65pt] (z1)--(u1)--(h1)--(v1)--(w1);
  \draw[black!75,line width=0.65pt] (z2)--(u2)--(h2)--(v2)--(w2);

  \node[sel,label=right:{\scriptsize Added to $S_{\mathrm{kill}}$ ($X$)}] at (-0.8,-1.85) {};
  \node[rem,label=right:{\scriptsize Removed from $D$ ($U$)}] at (2.4,-1.85) {};
  \node[undom,label=right:{\scriptsize Potentially undominated (blue fill; $e\in U$ also undominated)}] at (5.3,-1.85) {};
\end{tikzpicture}
\caption{The $|D|-1$ kill-set exchange $S_{\mathrm{kill}}=(D\setminus U)\cup X$ in the proof of Theorem~\ref{thm:girth8}. Each $z_i\in C_e\setminus\{x\}$ yields a distinct degree-$2$ center $h_i$ with $C_{h_i}=\{u_i,v_i\}$. Removing $|Z|+2$ centers and inserting $|Z|+1$ vertices produces an independent ve-dominating set of size $|D|-1$.}
\label{fig:g8kill}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:conj1}]
Since $g(C_9)=9$, Theorem~\ref{thm:girth8} immediately rules out $g(G)=8$ and $g(G)\ge 10$ whenever $\delta(G)\ge 2$, and rules out $g(G)\ge 8$ whenever $\delta(G)\ge 3$ (as $C_9$ is $2$-regular). For part~(iii), $C_9$ is well-ve-dominated (\cite[Observation~2.1]{BK26}; \leanid{cycleGraph9\_isWellVEDominated}): any ve-dominating set of size $\le 2$ dominates at most $6$ vertices in at most $2$ arcs, leaving an undominated edge; conversely, for any ve-dominating set $D$ with $|D|\ge 4$, choosing any $4$ distinct vertices $S\subseteq D$ partitions $C_9\setminus S$ into $4$ gaps summing to $5$, so at least one $x\in S$ has adjacent gaps in $S$ summing to $\le 2$, which implies that all four edges incident to $N[x]$ are already ve-dominated by $S\setminus\{x\}\subseteq D\setminus\{x\}$, making $D$ non-minimal. Hence every minimal ve-dominating set of $C_9$ has size~$3$. Thus no connected proper well-ve-covered graph with $\delta(G)\ge 2$ can be isomorphic to $C_9$, so $g(G)\le 7$.
\end{proof}

\section{Proof of Theorem~\ref{thm:girth7}: Nonexistence of Efficient Dominating Sets at Girth \texorpdfstring{$\ge 7$}{>= 7}}\label{sec:girth7}

We prove Theorem~\ref{thm:girth7} by contradiction. Throughout Sections~\ref{sec:g7-3ce}–\ref{sec:g7-cases}, assume $G$ is a finite nonempty well-ve-covered graph with $\delta(G)\ge 3$, $g(G)\ge 7$, and an efficient dominating set~$D$, and set
\[
  D_3 = \{h\in D : \deg(h)=3\}, \qquad D_4 = D\setminus D_3 = \{h\in D : \deg(h)\ge 4\}, \qquad W = V(G)\setminus D.
\]
Let $N=|D|$, $k=|D_3|$, and $M=|W|=\sum_{d\in D}\deg(d)$. For $d\in D$ and $s\in C_d$, define the set of neighboring blocks hit by $s$:
\[
  E_s \;=\; \{e\in D\setminus\{d\} : \exists x\in C_e,\; sx\in E(G)\},
\]
and for any vertex $u\in V(G)$, write
\[
  B_s(u) \;=\; \{f\in E_s : \exists w\in C_f,\; uw\in E(G)\}.
\]
Because $C_d$ is independent and there is at most one edge between $C_d$ and any $C_e$ (Lemma~\ref{lem:blocks}(i)–(ii)), we have $|E_s|=\deg(s)-1\ge 2$, and $E_{s_1}\cap E_{s_2}=\varnothing$ for distinct $s_1,s_2\in C_d$. We also write $E_u^* = E_u\cap D_3$ for the set of degree-$3$ blocks hit by $u\in W$, and for $a\in C_d$, $x\in C_e$ ($ax\in E$), $z\in C_e\setminus\{x\}$, we set
\[
  A_a(z) = B_a(z)\setminus\{e\}, \qquad A_a^*(z) = A_a(z)\cap D_3, \qquad B_s^*(u) = B_s(u)\cap D_3.
\]
We first develop the local exchange machinery (Subsections~\ref{sec:g7-3ce}–\ref{sec:g7-deg5}), then eliminate all connected instances by splitting on $|D_4|\in\{0,1,\ge 2\}$ (Subsection~\ref{sec:g7-cases}), and finally drop connectivity by restricting to a connected component (Subsection~\ref{sec:g7-drop}).

\subsection{Three-Center Exchange and Existence of Degree-\texorpdfstring{$3$}{3} Centers}\label{sec:g7-3ce}

\begin{lemma}[Girth-$7$ Three-Center Exchange; cf.~{\cite[Lemma~3.8]{BK26}}]\label{lem:3ce-g7}
Let $d,e,f\in D$ be distinct, $a,b\in C_d$ distinct, $x\in C_e$ with $ax\in E(G)$, and $y\in C_f$ with $by\in E(G)$. Call a pair $(z,w)\in(C_e\setminus\{x\})\times(C_f\setminus\{y\})$ \emph{valid} if $zw,xw,yz\notin E(G)$ and any edge between $C_e$ and $C_f$ has an endpoint in $\{x,y,z,w\}$. For every valid pair $(z,w)$, there exists a center $h\in D\setminus\{d,e,f\}$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $h\in D_3$ (i.e., $\deg(h)=3$), with $C_h=\{t,u,v\}$ pairwise distinct;
  \item $t$ is adjacent to $a$ or $b$ (so $h\in (E_a\setminus\{e\})\cup(E_b\setminus\{f\})$), $z\sim u$, and $w\sim v$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $T=\{a,b,z,w\}$ and $S=(D\setminus\{d,e,f\})\cup T$. By Lemma~\ref{lem:blocks} and validity of $(z,w)$, $S$ is independent of size $|D|+1$ and ve-dominating (undominated vertices lie in $(C_d\setminus\{a,b\})\cup(C_e\setminus\{x,z\})\cup(C_f\setminus\{y,w\})$, which is independent because any cross-edge is already accounted for by $ax$, $by$, or the validity condition). The conditions $xw,yz\notin E$ guarantee that $x\in\mathrm{priv}(S,a)$ and $y\in\mathrm{priv}(S,b)$, while $e\in\mathrm{priv}(S,z)$ and $f\in\mathrm{priv}(S,w)$ hold automatically.

Since $|S|=|D|+1$, $S$ is not minimal, so some $h\in D\setminus\{d,e,f\}$ has every vertex of $C_h$ adjacent to $T$. By Lemma~\ref{lem:blocks}(ii), each of $\{a,b\}$, $\{z\}$, and $\{w\}$ hits at most one vertex of $C_h$. Therefore $|C_h|\le 3$. Since $\delta(G)\ge 3$, equality holds: $\deg(h)=3$ and the three vertices of $C_h=\{t,u,v\}$ match bijectively with $\{a,b\}$, $z$, and $w$.
\end{proof}

\begin{proposition}[Existence of a Degree-$3$ Center]\label{prop:d3-nonempty}
$D_3\neq\varnothing$. In particular, $\delta(G)\ge 4$ is impossible.
\end{proposition}

\begin{proof}
Since $G$ is nonempty, $D\neq\varnothing$. Pick any $d\in D$, distinct $a,b\in C_d$ ($\deg(d)\ge 3$), and outside neighbors $x\in C_e$ of $a$ and $y\in C_f$ of $b$ ($e,f\in D\setminus\{d\}$). Since $g\ge 7$, $e\neq f$ and $xy\notin E$ (else the $5$-cycle $d\text{--}a\text{--}x\text{--}y\text{--}b\text{--}d$). Because $|C_e\setminus\{x\}|\ge 2$ and $|C_f\setminus\{y\}|\ge 2$, a valid pair $(z,w)$ always exists regardless of the at most one $C_e$--$C_f$ edge $u_0v_0$: if no edge exists, any $(z,w)$ works; if $u_0=x$, pick $w\in C_f\setminus\{y,v_0\}$ and any $z\in C_e\setminus\{x\}$; if $v_0=y$, pick $z\in C_e\setminus\{x,u_0\}$ and any $w\in C_f\setminus\{y\}$; if $u_0\neq x$ and $v_0\neq y$, pick $(u_0,w)$ with $w\in C_f\setminus\{y,v_0\}$. Lemma~\ref{lem:3ce-g7} produces $h\in D_3$, ruling out $\delta(G)\ge 4$.
\end{proof}

\subsection{Kill-Set Lemma, Quotient Completeness, \texorpdfstring{$D_3$}{D\_3}-Density, and Exact Moore Sum}\label{sec:g7-quotient}

\begin{lemma}[Girth-$7$ Kill-Set Lemma]\label{lem:kill-g7}
Let $d,e,f\in D$ be distinct, $a\in C_d$, and $x\in C_e$ with $ax\in E(G)$. It is impossible that every $z\in C_e\setminus\{x\}$ admits a center $h_z\in D_3\setminus\{d,e,f\}$ with $C_{h_z}=\{t_z,u_z,v_z\}$ pairwise distinct, $at_z\in E(G)$, $zu_z\in E(G)$, and some $w_z\in C_f$ with $w_z v_z\in E(G)$.
\end{lemma}

\begin{proof}
Suppose such $(h_z,t_z,u_z,v_z,w_z)$ exist for all $z\in Z=C_e\setminus\{x\}$. By Lemma~\ref{lem:blocks}(ii) on $C_e$--$C_{h_z}$, the centers $h_z$ are pairwise distinct. Set
\[
  U = \{d,e\}\cup\{h_z : z\in Z\}, \qquad X = \{a\}\cup\{u_z : z\in Z\}, \qquad S_{\mathrm{kill}} = (D\setminus U)\cup X.
\]
Then $|S_{\mathrm{kill}}|=|D|-1$. The set $X$ is independent: $au_z\notin E$ (unique $C_d$--$C_{h_z}$ edge is $at_z$ with $t_z\neq u_z$) and $u_{z_1}u_{z_2}\notin E$ ($5$-cycle through $e$). Every vertex outside $(C_d\setminus\{a\})\cup\{e\}\cup\{v_z : z\in Z\}$ is dominated by $S_{\mathrm{kill}}$ (in $N[h_z]$, $a$ dominates $t_z$ while $u_z\in S_{\mathrm{kill}}$ dominates $h_z$ and itself). The potential undominated set is independent: $C_d\setminus\{a\}$ is independent; $e\in D$ has no edges to $C_d$ or $C_{h_z}$; $c\sim v_z$ ($c\in C_d\setminus\{a\}$) contradicts uniqueness of the $C_d$--$C_{h_z}$ edge $at_z$; and $v_{z_1}\sim v_{z_2}$ ($z_1\neq z_2$) yields a $3$-cycle (if $w_{z_1}=w_{z_2}$) or a $5$-cycle through $f$ (if $w_{z_1}\neq w_{z_2}$). Thus $S_{\mathrm{kill}}$ is independent ve-dominating of size $|D|-1$, contradicting well-ve-coveredness.
\end{proof}

\begin{lemma}[No-Gap Lemma]\label{lem:nogap}
For distinct $d,e,f\in D$, distinct $a,b\in C_d$, $x\in C_e$ ($ax\in E$), and $y\in C_f$ ($by\in E$), there exists an edge between $C_e$ and $C_f$.
\end{lemma}

\begin{proof}
If no $C_e$--$C_f$ edge exists, every $(z,w)\in (C_e\setminus\{x\})\times(C_f\setminus\{y\})$ is valid. Color $(z,w)$ red if Lemma~\ref{lem:3ce-g7} outputs $h\in E_a\setminus\{e\}$ and blue if $h\in E_b\setminus\{f\}$. If every row $z\in C_e\setminus\{x\}$ contains a red cell, Lemma~\ref{lem:kill-g7} yields a contradiction; otherwise some row $z_0$ is entirely blue, and Lemma~\ref{lem:kill-g7} applied symmetrically to $(d,f,e,b,y)$ (with constant witness $z_0\in C_e$) yields a contradiction.
\end{proof}

\begin{lemma}[Master Density Lemma]\label{lem:master}
For any distinct $d,e\in D$, $a\in C_d$, and $x\in C_e$ with $ax\in E(G)$, there exists a center $h\in (E_a\setminus\{e\})\cap D_3$ such that $C_e\setminus\{x\}$ has an edge to~$C_h$.
\end{lemma}

\begin{proof}
Suppose no center in $(E_a\setminus\{e\})\cap D_3$ receives an edge from $C_e\setminus\{x\}$. Pick $b\in C_d\setminus\{a\}$. Then for every $f\in E_b$ (with $by\in E$, $y\in C_f$) and every valid pair $(z,w)$ for $(d,e,f,a,b,x,y)$, the center $h$ from Lemma~\ref{lem:3ce-g7} cannot lie in $E_a\setminus\{e\}$ and must lie in $E_b\setminus\{f\}$.

We claim that for \emph{every} $f\in E_b$, the unique $C_e$--$C_f$ edge $u_0v_0$ (guaranteed by Lemma~\ref{lem:nogap}) must satisfy $u_0=x$. Suppose instead $u_0\neq x$, and pick $z_1\in C_e\setminus\{x,u_0\}$ (using $\deg(e)\ge 3$). Then for every $w\in C_f\setminus\{y\}$:
\begin{itemize}[leftmargin=1.5em]
  \item if $w=v_0$, then $(z_1,v_0)$ is valid (covering $u_0v_0$ at $v_0$);
  \item if $v_0=y$, then $(z_1,w)$ is valid (covering $u_0y$ at $y$);
  \item if $w\neq v_0$ and $v_0\neq y$, then $(u_0,w)$ is valid (covering $u_0v_0$ at $u_0$).
\end{itemize}
In all three cases, Lemma~\ref{lem:3ce-g7} gives $h_w\in (E_b\setminus\{f\})\cap D_3$ and a witness $z_w\in\{z_1,u_0\}\subseteq C_e$, contradicting Lemma~\ref{lem:kill-g7} applied to $(d,f,e,b,y)$.

Hence for every $f\in E_b$, the $C_e$--$C_f$ edge is $xw_0$ with $w_0\in C_f\setminus\{y\}$. Fix one $f\in E_b$, pick $z\in C_e\setminus\{x\}$ and $w\in C_f\setminus\{y,w_0\}$. Then $(z,w)$ is valid, so Lemma~\ref{lem:3ce-g7} returns $h\in E_b\setminus\{f\}$ with an edge $zu$ ($u\in C_h$). Yet our claim applied to $h\in E_b$ produces an edge $xw_0'$ between $C_e$ and $C_h$ with $x\neq z$, contradicting Lemma~\ref{lem:blocks}(ii).
\end{proof}

\begin{proposition}[Quotient Completeness, $D_3$-Density, and Exact Moore Identities]\label{prop:quotient-moore}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item For every $a\in W$, $|E_a^*|=|E_a\cap D_3|\ge 2$.
  \item If $G$ is connected, then between every two distinct blocks $C_d$ and $C_q$ ($d,q\in D$) there is a unique edge of $G$ ($G/D\cong K_N$). Consequently, for every $d\in D$,
  \[
    \sum_{u\in C_d}(\deg(u)-1) = N-1, \qquad
    \sum_{u\in C_d}|E_u^*| = |D_3\setminus\{d\}|,
  \]
  which yields $k\ge 7$ and $2\deg(d)\le k$ for every $d\in D_4$.
  \item If $G$ is connected, then letting $Q_d=\sum_{u\in C_d}(\deg(u)-1)^2$ for $d\in D$,
  \begin{align*}
    \sum_{d\in D} Q_d &= \sum_{x\in W}(\deg(x)-1)^2 \le (N-1)M, \\
    \deg(d)\,Q_d &\ge (N-1)^2 \quad (\forall d\in D), \qquad\text{and}\qquad N^2(N-1)\le M^2.
  \end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
(i)~Given $a\in C_d$, pick any $e\in E_a$ ($ax\in E$). Lemma~\ref{lem:master} at $(d,e,a,x)$ gives $h_1\in (E_a\setminus\{e\})\cap D_3$ ($at_1\in E$). Applying Lemma~\ref{lem:master} a second time at $(d,h_1,a,t_1)$ gives a second center $h_2\in (E_a\setminus\{h_1\})\cap D_3$, so $|E_a^*|\ge 2$.

(ii)~Define the block quotient graph $G/D$ on vertex set $D$ by declaring distinct $d,q\in D$ adjacent (written $d\sim_{G/D} q$) if there is an edge between $C_d$ and $C_q$. Because $G$ is connected, $G/D$ is connected. If $G/D$ is not complete, walking along a path in $G$ produces three distinct centers $d,e,q\in D$ with $d\sim_{G/D} e$, $e\sim_{G/D} q$, and $d\not\sim_{G/D} q$. Let $ax$ ($a\in C_d,x\in C_e$) and $w_e u_q$ ($w_e\in C_e, u_q\in C_q$) be the respective edges. By Lemma~\ref{lem:nogap} at center $e$, $w_e=x$ (else $d\sim_{G/D} q$). Now apply Lemma~\ref{lem:master} to $(d,e,a,x)$ to obtain $p\in E_a\setminus\{e\}$ ($a\sim t\in C_p$) with an edge $zs$ ($z\in C_e\setminus\{x\}$, $s\in C_p$). Note $p\neq q$ since $d\sim_{G/D} p$. Applying Lemma~\ref{lem:nogap} at center $e$ to $(x,z)$ gives an edge $v_q v_p$ between $C_q$ and $C_p$; applying Lemma~\ref{lem:nogap} at center $p$ to $(t,v_p)$ forces $v_p=t$ (else $d\sim_{G/D} q$). Then $a\text{--}x\text{--}u_q\text{--}t\text{--}a$ (if $u_q=v_q$) is a $4$-cycle, and $a\text{--}x\text{--}u_q\text{--}q\text{--}v_q\text{--}t\text{--}a$ (if $u_q\neq v_q$) is a $6$-cycle, contradicting $g(G)\ge 7$. Uniqueness of each inter-block edge follows from Lemma~\ref{lem:blocks}(ii).

Hence for every $d\in D$, the sets $\{E_u : u\in C_d\}$ partition $D\setminus\{d\}$ and $\{E_u^* : u\in C_d\}$ partition $D_3\setminus\{d\}$, giving the two displayed sums. Taking any $h_0\in D_3$ (Proposition~\ref{prop:d3-nonempty}) gives $k-1=\sum_{u\in C_{h_0}}|E_u^*|\ge 2\cdot 3=6$, so $k\ge 7$; and for $d\in D_4$, $k=\sum_{u\in C_d}|E_u^*|\ge 2\deg(d)$.

(iii)~For $u\in W$, let $N_1(u)=N(u)\cap W$ (so $|N_1(u)|=\deg(u)-1$) and $N_2(u)=\bigcup_{x\in N_1(u)}(N_1(x)\setminus\{u\})$. Since $g(G)\ge 7$, for each fixed $d\in D$ the radius-$2$ balls $B(u)=\{u\}\cup N_1(u)\cup N_2(u)\subseteq W$ ($u\in C_d$) are pairwise disjoint (any collision creates a cycle of length $\le 6$ through $d$), and $|B(u)|=1+\sum_{x\in N_1(u)}|N_1(x)|$ (no $3$- or $4$-cycle). Hence for every $d\in D$,
\[
  \sum_{u\in C_d}\Bigl(1+\sum_{x\in N_1(u)}|N_1(x)|\Bigr) \;\le\; M.
\]
Summing over all $d\in D$ and using that $\{C_d : d\in D\}$ partitions $W$, double counting along edges of $G[W]$ yields
\[
  M + \sum_{x\in W}(\deg(x)-1)^2 \;\le\; N M, \qquad\text{so}\qquad \sum_{d\in D} Q_d \;=\; \sum_{x\in W}(\deg(x)-1)^2 \;\le\; (N-1)M.
\]
Applying Cauchy--Schwarz to each block $C_d$ (with $\sum_{u\in C_d}(\deg(u)-1)=N-1$) gives $\deg(d)\,Q_d\ge (N-1)^2$, and applying Cauchy--Schwarz to $W$ (with $\sum_{x\in W}(\deg(x)-1)=N(N-1)$) gives $N^2(N-1)^2\le M\sum_{x\in W}(\deg(x)-1)^2\le (N-1)M^2$, hence $N^2(N-1)\le M^2$.
\end{proof}

\subsection{Strengthened Empty-\texorpdfstring{$A_a^*(z)$}{A\_a*(z)} Forcing and Impossibility of \texorpdfstring{$\Delta(G)\le 4$}{Delta(G) <= 4}}\label{sec:g7-deg5}

\begin{lemma}[Strengthened Empty-$A_a^*(z)$ Forcing]\label{lem:empty-Aa-star}
Let $d,e\in D$ be distinct, $a\in C_d$, $x\in C_e$ with $ax\in E(G)$, and $z\in C_e\setminus\{x\}$. If $A_a^*(z)=\varnothing$, then $|B_b^*(z)|\ge 2$ for every $b\in C_d\setminus\{a\}$. Consequently,
\[
  |E_z^*| \;\ge\; 2(\deg(d)-1), \qquad\text{and in particular}\qquad \deg(z) \;\ge\; 2\deg(d)-1 \;\ge\; 5.
\]
\end{lemma}

\begin{proof}
Fix $b\in C_d\setminus\{a\}$. Observe first that for any $f\in (E_b\cap D_3)\setminus B_b^*(z)$ (with $by\in E$, $y\in C_f$), since $f\in D_3$ and $f\notin B_b^*(z)=B_b(z)\cap D_3$, we have $f\notin B_b(z)$, so $z$ has no edge to $C_f$. Let $u_1v_1$ be the unique $C_e$--$C_f$ edge (Lemma~\ref{lem:nogap}); since $u_1\neq z$, taking $w\in C_f\setminus\{y,v_1\}$ if $u_1=x$, any $w\in C_f\setminus\{y\}$ if $v_1=y$, and $w=v_1$ otherwise makes $(z,w)$ valid for $(d,e,f,a,b,x,y)$. Applying Lemma~\ref{lem:3ce-g7} to $(z,w)$ produces $h\in (E_a\setminus\{e\})\cup(E_b\setminus\{f\})$ with $h\in D_3$ and $z$ adjacent to $C_h$; since $A_a^*(z)=\varnothing$, we must have $h\in B_b^*(z)$, with $C_h=\{t,u,v\}$ pairwise distinct, $bt\in E$, and $zu\in E$.

Now suppose $|B_b^*(z)|\le 1$. By Proposition~\ref{prop:quotient-moore}(i), $|E_b\cap D_3|\ge 2$, so we may pick $f\in (E_b\cap D_3)\setminus B_b^*(z)$ and obtain $f_0\in B_b^*(z)$ with $C_{f_0}=\{t_0,u_0,v_0\}$, $bt_0\in E$, and $zu_0\in E$. Then $(z,v_0)$ is valid for $(d,e,f_0,a,b,x,t_0)$ (the unique $C_e$--$C_{f_0}$ edge $zu_0$ is incident to $z$, and $t_0,u_0,v_0$ are pairwise distinct). Lemma~\ref{lem:3ce-g7} applied to $(z,v_0)$ produces $h'\in D_3\setminus\{d,e,f_0\}$ in $A_a^*(z)\cup B_b^*(z)=B_b^*(z)$—a second distinct element of $B_b^*(z)$, contradiction.

Hence $|B_b^*(z)|\ge 2$ for every $b\in C_d\setminus\{a\}$. Because the sets $B_b^*(z)\subseteq E_b\cap D_3$ are pairwise disjoint across $b\in C_d\setminus\{a\}$ and all lie in $E_z^*$, we obtain $|E_z^*|\ge \sum_{b\in C_d\setminus\{a\}}|B_b^*(z)|\ge 2(\deg(d)-1)$, and hence $\deg(z)=1+|E_z|\ge 1+|E_z^*|\ge 2\deg(d)-1\ge 5$.
\end{proof}

\begin{proposition}[Impossibility of $\Delta(G)\le 4$]\label{prop:no-delta4}
It is impossible that $\Delta(G)\le 4$. In particular, for every $r\ge 3$, $G$ cannot be $r$-regular.
\end{proposition}

\begin{proof}
Suppose $\Delta(G)\le 4$. For every edge $ax$ ($a\in C_d, x\in C_e$, $d\neq e$), every $z\in C_e\setminus\{x\}$ has $\deg(z)\le 4<5$, so by Lemma~\ref{lem:empty-Aa-star} each $z$ hits some block $h_z\in A_a^*(z)\subseteq E_a\setminus\{e\}$. By Lemma~\ref{lem:blocks}(ii), $z\mapsto h_z$ is injective, whence
\[
  \deg(e)-1 = |C_e\setminus\{x\}| \le |E_a\setminus\{e\}| = \deg(a)-2.
\]
With $3\le\deg(e)$ and $\deg(a)\le 4$, this forces $\deg(e)=3$ and $\deg(a)=4$. Since every block vertex has an outside edge, $G$ is strictly $(3,4)$-biregular: $\deg(h)=3$ for all $h\in D$ and $\deg(u)=4$ for all $u\in W$.

Fix any $d\in D$ (using nonemptiness) and write $C_d=\{a,b,c\}$. Pick $e_1\in E_a$ ($ax_1\in E$, $x_1\in C_{e_1}$) and write $C_{e_1}=\{x_1,z_1,z_2\}$. Since $|E_a\setminus\{e_1\}|=\deg(a)-2=2$, the injection $z\mapsto h_z$ maps $z_1,z_2$ bijectively onto $E_a\setminus\{e_1\}=\{e_2,e_3\}$, say $z_1\sim u_2\in C_{e_2}$ and $z_2\sim u_3\in C_{e_3}$; in particular, $e_2$ is the unique block in $E_a\setminus\{e_1\}$ hit by $z_1$. Letting $at_2\in E$ ($t_2\in C_{e_2}$), we have $t_2\neq u_2$ (else the $5$-cycle $a\text{--}x_1\text{--}e_1\text{--}z_1\text{--}u_2\text{--}a$), so write $C_{e_2}=\{t_2,u_2,v_2\}$.

For each $s\in\{b,c\}$, we have $|E_s|=3$, and we establish a symmetric lower bound on $|B_s(v_2)|$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item If $|B_s(z_1)|=0$, then $|B_s(v_2)|=3$. Indeed, for each $f\in E_s$, $z_1$ has no edge to $C_f$, so choosing a valid pair $(z_1,w)$ and applying Lemma~\ref{lem:3ce-g7} forces the blocked center $h$ into $E_a\setminus\{e_1\}$ (as $B_s(z_1)=\varnothing$), hence $h=e_2$; since $at_2, z_1u_2\in E$, the third vertex $v_2$ of $C_{e_2}$ must be adjacent to $w\in C_f$.
  \item If $|B_s(z_1)|=1$, say $B_s(z_1)=\{f_1\}$ ($s\sim y_1\in C_{f_1}$, $z_1\sim p_1\in C_{f_1}$), then $|B_s(v_2)|\ge 2$. Write $E_s\setminus\{f_1\}=\{f_2,f_3\}$. For each $i\in\{2,3\}$, $z_1$ has no edge to $C_{f_i}$; taking a valid pair $(z_1,w_i)$ in Lemma~\ref{lem:3ce-g7} forces the blocked center $h_i$ into $\{e_2,f_1\}$.
  \begin{itemize}[leftmargin=1.5em]
    \item If $p_1=y_1$, then $h_i\neq f_1$ (since $t',u'\in C_{h_i}$ must be distinct, whereas $sy_1$ and $z_1y_1$ share $y_1$), so $h_2=h_3=e_2$, yielding $f_2,f_3\in B_s(v_2)$.
    \item If $p_1\neq y_1$, write $C_{f_1}=\{y_1,p_1,q_1\}$. Then $(z_1,q_1)$ is valid for $(d,e_1,f_1,a,s,x_1,y_1)$, and its blocked center $h\neq f_1$ must be $e_2$, forcing $v_2\sim q_1$, so $f_1\in B_s(v_2)$. If $h_2=e_2$ or $h_3=e_2$, we immediately get $|B_s(v_2)|\ge 2$. Otherwise $h_2=h_3=f_1$, forcing $q_1$ to hit \emph{both} $C_{f_2}$ and $C_{f_3}$; by Lemma~\ref{lem:blocks}(ii), $p_1\in C_{f_1}\setminus\{y_1\}$ then has no neighbor in $E_s\setminus\{f_1\}=\{f_2,f_3\}$, so Lemma~\ref{lem:empty-Aa-star} gives $\deg(p_1)\ge 5$, contradicting $\Delta(G)\le 4$.
  \end{itemize}
\end{enumerate}

Finally, count neighbors of $z_1$ and $v_2$ (both have degree~$4$): $z_1$ is adjacent to $e_1$, to $u_2\in C_{e_2}$, and to distinct vertices across $B_b(z_1)$ and $B_c(z_1)$, so $|B_b(z_1)|+|B_c(z_1)|\le 2$; similarly, $v_2$ is adjacent to $e_2$, to at least one block in $E_a\setminus\{e_2\}$ (by Lemma~\ref{lem:empty-Aa-star}, since $\deg(v_2)=4<5$), and to distinct vertices across $B_b(v_2)$ and $B_c(v_2)$, so $|B_b(v_2)|+|B_c(v_2)|\le 2$. If $|B_b(z_1)|=0$, then~(i) gives $|B_b(v_2)|=3>2$; symmetrically $|B_c(z_1)|\neq 0$. Thus $|B_b(z_1)|=|B_c(z_1)|=1$, and~(ii) gives $|B_b(v_2)|+|B_c(v_2)|\ge 4>2$, a contradiction. The nonexistence of $r$-regular graphs ($r\ge 3$) follows immediately from Proposition~\ref{prop:d3-nonempty} (for $r\ge 4$) and this result (for $r=3$).
\end{proof}

\subsection{Elimination of All Connected Instances: \texorpdfstring{$t=0$}{t = 0}, \texorpdfstring{$t=1$}{t = 1}, and \texorpdfstring{$t\ge 2$}{t >= 2}}\label{sec:g7-cases}

Assume now that $G$ is \emph{connected}, so Proposition~\ref{prop:quotient-moore}(ii)–(iii) applies, and set $t=|D_4|=N-k$. We first record two short auxiliary lemmas.

\begin{lemma}[High-Degree Center Forces $k\ge 11$]\label{lem:k11}
If $D_4\neq\varnothing$ (i.e., $t\ge 1$), then $k=|D_3|\ge 11$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $d\in D_4$ ($\deg(d)\ge 4$) and $k\le 10$. By Proposition~\ref{prop:quotient-moore}(ii), $\sum_{a\in C_d}|E_a^*|=k\le 10<12\le 3\deg(d)$, so some $a\in C_d$ satisfies $|E_a^*|\le 2$, hence $|E_a^*|=2$ by Proposition~\ref{prop:quotient-moore}(i). Choose $e\in E_a^*$ ($a\sim x\in C_e$, $\deg(e)=3$). Then $|E_a^*\setminus\{e\}|=1$ while $|C_e\setminus\{x\}|=2$. By Lemma~\ref{lem:blocks}(ii), at most one vertex of $C_e\setminus\{x\}$ hits the unique center in $E_a^*\setminus\{e\}$, so some $z_0\in C_e\setminus\{x\}$ satisfies $A_a^*(z_0)=\varnothing$. By Lemma~\ref{lem:empty-Aa-star}, $|E_{z_0}^*|\ge 2(\deg(d)-1)\ge 6$. Since the other two vertices of $C_e$ each have $|E_u^*|\ge 2$ (Proposition~\ref{prop:quotient-moore}(i)), Proposition~\ref{prop:quotient-moore}(ii) at $e\in D_3$ yields
\[
  k-1 \;=\; \sum_{u\in C_e}|E_u^*| \;\ge\; 6+2+2 \;=\; 10,
\]
whence $k\ge 11$, contradiction.
\end{proof}

\begin{lemma}[No $4$-Regular Triangle-Free Graph on $9$ Vertices]\label{lem:4reg9}
No triangle-free simple graph $H$ on $9$ vertices is $4$-regular.
\end{lemma}

\begin{proof}
Suppose $H$ is $4$-regular and triangle-free on $9$ vertices. Fix $v_0\in V(H)$, let $I=N_H(v_0)$ ($|I|=4$) and $R=V(H)\setminus(\{v_0\}\cup I)$ ($|R|=4$). Since $H$ is triangle-free, $I$ is independent; each $u\in I$ is adjacent to $v_0$ and to $3$ vertices of $R$, giving $\sum_{r\in R}|N_H(r)\cap I|=\sum_{u\in I}|N_H(u)\cap R|=12$. As every $r\in R$ satisfies $|N_H(r)\cap I|+|N_H(r)\cap R|=4$, summing over $R$ yields $\sum_{r\in R}|N_H(r)\cap R|=16-12=4$. Pick an edge $r_1r_2$ inside $H[R]$. We claim $|N_H(r_1)\cap R|+|N_H(r_2)\cap R|\le 3$: otherwise $\sum_{r\in R\setminus\{r_1,r_2\}}|N_H(r)\cap R|=0$, which forces $N_H(r_1)\cap R\subseteq\{r_2\}$ and $N_H(r_2)\cap R\subseteq\{r_1\}$, contradicting $|N_H(r_1)\cap R|+|N_H(r_2)\cap R|\ge 4$. Hence
\[
  |N_H(r_1)\cap I|+|N_H(r_2)\cap I| \;=\; 8 - \bigl(|N_H(r_1)\cap R|+|N_H(r_2)\cap R|\bigr) \;\ge\; 5 \;>\; 4 = |I|,
\]
so $r_1$ and $r_2$ share a neighbor $u\in I$, forming a triangle $r_1\text{--}r_2\text{--}u\text{--}r_1$.
\end{proof}

We now eliminate all three cases $t=0$, $t=1$, and $t\ge 2$.

\begin{proposition}[Case $t=0$]\label{prop:t0}
It is impossible that $D_4=\varnothing$ (i.e., $\deg(d)=3$ for all $d\in D$).
\end{proposition}

\begin{proof}
Suppose $D_3=D$, so $k=N$ and $M=3N$. By Proposition~\ref{prop:quotient-moore}(ii)–(iii), $7\le N$ and $N^2(N-1)\le M^2=9N^2$, whence $N\in\{7,8,9,10\}$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{$N\in\{7,8\}$:} For every $d\in D$ and $v\in C_d$, $\sum_{u\in C_d}(\deg(u)-1)=N-1\le 7$ with each term $\ge 2$, forcing $\deg(v)-1\le 7-4=3$, i.e., $\deg(v)\le 4$. Thus $\Delta(G)\le 4$, contradicting Proposition~\ref{prop:no-delta4}.
  \item \emph{$N=10$:} Here $M=30$ and $(N-1)M=270$. For every $d\in D$, Proposition~\ref{prop:quotient-moore}(iii) gives $3Q_d\ge 9^2=81$, so $Q_d\ge 27$. By Proposition~\ref{prop:no-delta4}, some vertex $v_0$ has $\deg(v_0)\ge 5$; necessarily $v_0\in C_{d_0}$ for some $d_0\in D$. Writing $x_0=\deg(v_0)-1\ge 4$ and $x_1,x_2$ for $\deg(u)-1$ on $C_{d_0}\setminus\{v_0\}$, we have $x_0+x_1+x_2=9$, and
  \[
    2\bigl(x_0^2+x_1^2+x_2^2\bigr) = (x_1-x_2)^2 + 3(x_0-4)^2 + 6(x_0-4) + 57 \ge 57,
  \]
  so $Q_{d_0}\ge 29$ (as $Q_{d_0}$ is an integer). Hence $\sum_{d\in D}Q_d\ge 9\cdot 27+29=272>270=(N-1)M$, contradicting Proposition~\ref{prop:quotient-moore}(iii).
  \item \emph{$N=9$:} Every block $C_d$ satisfies $|C_d|=3$ and $\sum_{u\in C_d}(\deg(u)-1)=8$ with each term $\ge 2$. First observe that for any inter-block edge $ax$ ($a\in C_d$, $x\in C_e$, $d\neq e$) with $\deg(a)=3$, we have $|E_a\setminus\{e\}|=1$ and $|C_e\setminus\{x\}|=2$, so by Lemma~\ref{lem:blocks}(ii) some $z\in C_e\setminus\{x\}$ satisfies $A_a(z)=\varnothing$ (and hence $A_a^*(z)=\varnothing$). Lemma~\ref{lem:empty-Aa-star} forces $\deg(z)\ge 5$; since $(\deg(x)-1)+(\deg(z)-1)+(\deg(z')-1)=8$ with $\deg(z)-1\ge 4$ and $\deg(x)-1,\deg(z')-1\ge 2$, this forces $\deg(x)=3$, $\deg(z)=5$, and $\deg(z')=3$.

  Now fix any $d\in D$. Since $3\cdot 3=9>8$, $C_d$ contains a vertex $a$ of degree~$3$. Pick an outside neighbor $x\in C_e$ of $a$; the observation applied to $(a,x)$ yields $\deg(x)=3$, and applied in reverse to $(x,a)$ forces $C_d$ to contain a unique vertex $v_d$ of degree~$5$ (with the other two vertices of $C_d$ having degree~$3$). Letting $V_5=\{v_d : d\in D\}$ ($|V_5|=9$), no vertex of degree~$3$ in $W$ can be adjacent to any $v\in V_5$ (else the observation forces $\deg(v)=3$). Thus every $v\in V_5$ has all $4$ of its neighbors in $W$ lying inside $V_5$, so $G[V_5]$ is a $4$-regular triangle-free graph on $9$ vertices, contradicting Lemma~\ref{lem:4reg9}. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Case $t=1$]\label{prop:t1}
It is impossible that $|D_4|=1$.
\end{proposition}

\begin{proof}
Suppose $D_4=\{d_0\}$, so $N=k+1$. By Lemma~\ref{lem:k11}, $k\ge 11$, and by Proposition~\ref{prop:quotient-moore}(ii), $2\deg(d_0)\le k$. Thus $2M=2(3k+\deg(d_0))\le 7k$. On the other hand, Proposition~\ref{prop:quotient-moore}(iii) gives $3Q_d\ge (N-1)^2=k^2$ for every $d\in D_3$, so
\[
  k^3 \;=\; \sum_{d\in D_3} k^2 \;\le\; 3\sum_{d\in D_3} Q_d \;\le\; 3\sum_{d\in D} Q_d \;\le\; 3(N-1)M \;=\; 3kM.
\]
Hence $2k^2\le 6M\le 21k$, giving $2k\le 21$ and $k\le 10$, contradicting $k\ge 11$.
\end{proof}

\begin{proposition}[Case $t\ge 2$]\label{prop:tge2}
It is impossible that $t=|D_4|\ge 2$.
\end{proposition}

\begin{proof}
Suppose $t=|D_4|\ge 2$, and set $S=\sum_{d\in D_4}\deg(d)$, so $M=3k+S$. By Lemma~\ref{lem:k11}, $k\ge 11$. By Proposition~\ref{prop:quotient-moore}(ii), $2\deg(d)\le k$ for every $d\in D_4$, and summing over $D_4$ gives $2S\le kt$.

\emph{Step A (Pairwise degree inequality on $D_4$).}
Let $d,e\in D_4$ be distinct ($r=\deg(d)\ge 4$, $\deg(e)\ge 4$), and let $ax$ ($a\in C_d, x\in C_e$) be the unique $C_d$--$C_e$ edge. Partition $Z=C_e\setminus\{x\}$ into $Z_1=\{z\in Z : A_a^*(z)\neq\varnothing\}$ and $Z_0=Z\setminus Z_1$. Since $e\notin D_3$, $A_a^*(z)\subseteq E_a^*$; by Lemma~\ref{lem:blocks}(ii), picking one center in $A_a^*(z)$ injects $Z_1$ into $E_a^*$, so $|Z_1|\le |E_a^*|$ and hence $|Z_0|+|E_a^*|+1\ge\deg(e)$. By Lemma~\ref{lem:empty-Aa-star}, every $z\in Z_0$ satisfies $|E_z^*|\ge 2r-2=2+(2r-4)$, while every $z\in C_e\setminus Z_0$ satisfies $|E_z^*|\ge 2$ (Proposition~\ref{prop:quotient-moore}(i)). Summing over $C_e$ via Proposition~\ref{prop:quotient-moore}(ii) gives
\[
  k \;=\; \sum_{z\in C_e}|E_z^*| \;\ge\; 2\deg(e) + (2r-4)|Z_0|.
\]
Multiplying $|Z_0|+|E_a^*|+1\ge\deg(e)$ by $2r-4\ge 4$ and adding $2\deg(e)$ yields
\begin{equation}\label{eq:pair-d4}
  (2r-2)\deg(e) \;\le\; k + (2r-4)\bigl(|E_a^*|+1\bigr).
\end{equation}

\emph{Step B (Block AM--GM and fraction-free $1/r$ cancellation).}
Fix $d\in D_4$ with $r=\deg(d)\ge 4$, and for each $a\in C_d$ let $E_a'=E_a\cap D_4$. Since $G/D\cong K_N$, the sets $\{E_a' : a\in C_d\}$ partition $D_4\setminus\{d\}$ (so $\sum_{a\in C_d}|E_a'|=t-1$), and $|E_a'|+|E_a^*|=|E_a|=\deg(a)-1$ for every $a\in C_d$. Summing~\eqref{eq:pair-d4} over all $e\in D_4\setminus\{d\}$ gives
\[
  (2r-2)(S-r) \;\le\; (k+2r-4)(t-1) + (2r-4)\sum_{a\in C_d}|E_a'|\,|E_a^*|.
\]
By AM--GM, $4|E_a'|\,|E_a^*|\le (|E_a'|+|E_a^*|)^2=(\deg(a)-1)^2$, so $4\sum_{a\in C_d}|E_a'|\,|E_a^*|\le Q_d$. Multiplying the displayed inequality by $2$ and substituting $4\sum|E_a'|\,|E_a^*|\le Q_d$ gives
\[
  4(r-1)(S-r) \;\le\; 2(k+2r-4)(t-1) + (r-2)Q_d.
\]
Using the algebraic identity $4(r-1)(S-r)-2(k+2r-4)(t-1)=4(r-2)(S-r-t+1)+(2k-4r)-(2kt-4S)$ together with $2k-4r\ge 0$, we obtain
\[
  4(r-2)(S-r-t+1) \;\le\; (r-2)Q_d + (2kt-4S).
\]
Now multiply this inequality by $r(N-1)^2>0$, multiply the block Cauchy--Schwarz inequality $(N-1)^2\le rQ_d$ (Proposition~\ref{prop:quotient-moore}(iii)) by $2(r-2)(2kt-4S)\ge 0$, and add. Because $r\ge 4$ implies $2(r-2)\ge r$, the term $r(2kt-4S)(N-1)^2$ is absorbed into $2(r-2)(2kt-4S)(N-1)^2$ (dropping the nonnegative remainder $(r-4)(2kt-4S)(N-1)^2$), yielding
\[
  r(r-2)\cdot 4(N-1)^2(S-r-t+1) \;\le\; r(r-2)\cdot\bigl((N-1)^2+4kt-8S\bigr)Q_d.
\]
Cancelling $r(r-2)\ge 8>0$ gives, for every $d\in D_4$,
\begin{equation}\label{eq:qd-lower}
  4(N-1)^2(S-\deg(d)-t+1) \;\le\; \bigl((N-1)^2+4kt-8S\bigr)Q_d.
\end{equation}

\emph{Step C (Global sum and Master Polynomial contradiction).}
Summing~\eqref{eq:qd-lower} over all $d\in D_4$ (using $\sum_{d\in D_4}\deg(d)=S$) yields
\begin{equation}\label{eq:sum-qd-lb}
  4(N-1)^2(t-1)(S-t) \;\le\; \bigl((N-1)^2+4kt-8S\bigr)\sum_{d\in D_4}Q_d.
\end{equation}
Meanwhile, Proposition~\ref{prop:quotient-moore}(iii) gives $3\sum_{d\in D_3}Q_d\ge k(N-1)^2$ and $\sum_{d\in D_3}Q_d+\sum_{d\in D_4}Q_d\le (N-1)(3k+S)$. Writing $Q=3S-k(k+t-10)$ (with $N=k+t$), we obtain
\[
  3\sum_{d\in D_4}Q_d \;\le\; 3(N-1)(3k+S)-k(N-1)^2 \;=\; (N-1)Q.
\]
In particular, $Q\ge 0$. Since $(N-1)^2+4kt-8S\ge (N-1)^2>0$ (as $2S\le kt$), multiplying~\eqref{eq:sum-qd-lb} by $3$, substituting $3\sum_{d\in D_4}Q_d\le (N-1)Q$, and cancelling $N-1>0$ yields
\[
  12(N-1)(t-1)(S-t) \;\le\; \bigl((N-1)^2+4kt-8S\bigr)Q.
\]
Multiplying by $3$ and substituting $3S=Q+k(k+t-10)$ and $N=k+t$ produces the exact polynomial identity
\begin{align}
  0 &\;\le\; 3\Bigl(\bigl((N-1)^2+4kt-8S\bigr)Q - 12(N-1)(t-1)(S-t)\Bigr) \notag\\
    &\;=\; -8Q^2 + c(k,t)\,Q - 12(k+t-1)(t-1)\bigl(k(k+t-10)-3t\bigr),\label{eq:master-poly}
\end{align}
where $c(k,t)=-5k^2-2kt-9t^2+86k+18t-9$. Note that $k(k+t-10)-3t=k(k-10)+(k-3)t>0$ since $k\ge 11$ and $t\ge 2$, so the constant term in~\eqref{eq:master-poly} is strictly negative.
\begin{itemize}[leftmargin=1.5em]
  \item If $t\ge 6$, then rewriting $c(k,t)$ around $(k,t)=(11,6)$ gives
  \[
    c(k,t) \;=\; -\Bigl(5(k-11)^2 + 2(k-11)(t-6) + 9(t-6)^2 + 36(k-11) + 112(t-6) + 16\Bigr) \;<\; 0,
  \]
  so every term on the right-hand side of~\eqref{eq:master-poly} is $\le 0$ and the last is $<0$, a contradiction.
  \item If $2\le t\le 5$, then $0\le 2Q=6S-2k(k+t-10)\le 3kt-2k(k+t-10)=k(t-2k+20)$ forces $2k\le t+20\le 25$, hence $k\in\{11,12\}$ and $t\ge 2k-20$. Writing $Q_{\max}=\lfloor k(t-2k+20)/2\rfloor$ and $C(k,t)=12(k+t-1)(t-1)(k(k+t-10)-3t)$, only six integer pairs $(k,t)$ remain:
  \begin{center}
  \footnotesize
  \begin{tabular}{@{}ccccc@{}}
  \toprule
  $(k,t)$ & $c(k,t)$ & $Q_{\max}$ & $C(k,t)$ & Upper bound $c(k,t)Q_{\max}-C(k,t)$ \\
  \midrule
  $(11,2)$ & $288$ & $0$ & $3{,}888$ & $-3{,}888 < 0$ \\
  $(11,3)$ & $239$ & $5$ & $10{,}920$ & $-9{,}725 < 0$ \\
  $(11,4)$ & $172$ & $11$ & $21{,}672$ & $-19{,}780 < 0$ \\
  $(11,5)$ & $87$ & $16$ & $36{,}720$ & $-35{,}328 < 0$ \\
  $(12,4)$ & $135$ & $0$ & $32{,}400$ & $-32{,}400 < 0$ \\
  $(12,5)$ & $48$ & $6$ & $52{,}992$ & $-52{,}704 < 0$ \\
  \bottomrule
  \end{tabular}
  \end{center}
  In all six cases, the right-hand side of~\eqref{eq:master-poly} is strictly negative, a contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Dropping Connectivity: Proof of Theorem~\ref{thm:girth7}}\label{sec:g7-drop}

\begin{proof}[Proof of Theorem~\ref{thm:girth7}]
Suppose for contradiction that $G$ is a finite nonempty well-ve-covered graph with $\delta(G)\ge 3$ and $g(G)\ge 7$ admitting an efficient dominating set~$D$. Pick any vertex $v_0\in V(G)$, let $C=\{v\in V(G) : v \text{ is reachable from } v_0 \text{ in } G\}$ be the vertex set of its connected component, and set $H=G[C]$, $D_C=D\cap C$, and $D_{\mathrm{out}}=D\setminus C$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $H$ is finite, nonempty ($v_0\in C$), and connected.
  \item Every cycle in $H$ is a cycle of the same length in $G$, so $g(H)\ge g(G)\ge 7$.
  \item Because no edge of $G$ crosses between $C$ and $V(G)\setminus C$, $\deg_H(u)=\deg_G(u)\ge 3$ for every $u\in C$, and $D_C$ is an efficient dominating set of~$H$.
  \item $H$ is well-ve-covered: for any minimal independent ve-dominating set $S$ of $H$, the disjoint union $S\cup D_{\mathrm{out}}$ is an independent ve-dominating set of $G$ (no cross-edges exist, $S$ ve-dominates $H$, and $D_{\mathrm{out}}$ dominates $V(G)\setminus C$). Moreover, every $u\in S$ retains its private neighbor in $C$, while every $d\in D_{\mathrm{out}}$ has a neighbor $p\in V(G)\setminus C$ (as $\deg_G(d)\ge 3$) whose unique neighbor in $D_{\mathrm{out}}$ is $d$ and which has no edge to $C$, so $p\in\mathrm{priv}_G(S\cup D_{\mathrm{out}},d)$. By the private-neighbor criterion, $S\cup D_{\mathrm{out}}$ is a minimal independent ve-dominating set of~$G$. Hence any two minimal independent ve-dominating sets $S_1,S_2$ of $H$ satisfy $|S_1|+|D_{\mathrm{out}}|=|S_2|+|D_{\mathrm{out}}|$, so $|S_1|=|S_2|$.
\end{enumerate}
Applying Propositions~\ref{prop:t0}–\ref{prop:tge2} to the connected graph $H$ and its efficient dominating set $D_C$ yields a contradiction in every case $t\in\{0,1,\ge 2\}$.
\end{proof}

\section{Canonical Examples and Benchmark Verification}\label{sec:examples}

To ground Theorems~\ref{thm:girth8} and~\ref{thm:girth7} in concrete classical graphs, our companion repository provides a zero-dependency Python~3 verification script (\texttt{verify\_examples.py}, run under \texttt{python3 -O}) at \url{https://github.com/king-tero/well-ve-covered-girth}, analyzing six canonical benchmarks (Table~\ref{tab:examples}): the cycles $C_9$ and $C_8$, the Petersen graph~\cite{Petersen1898}, the Heawood graph~\cite{Heawood1890}, the McGee graph~\cite{McGee60} (the unique $(3,7)$-cage~\cite{Tutte66}), and the Coxeter graph~\cite{Tutte60,Biggs73}.

\begin{table}[htbp]
\centering
\caption{Canonical benchmark graphs verified by \texttt{verify\_examples.py}.}
\label{tab:examples}
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}L{2.55cm}ccccL{2.55cm}Y@{}}
\toprule
Graph & $n$ & $r$ & $g$ & Eff.\ dom.\ sets & Min.\ indep.\ ve-dom.\ sizes & Remarks \\
\midrule
$C_9$ & $9$ & $2$ & $9$ & $3$ & $\{3\}$ & Well-ve-dominated (Thm.~\ref{thm:girth8}) \\
$C_8$ & $8$ & $2$ & $8$ & $0$ & $\{2,3\}$ & Not well-ve-covered \\
Petersen & $10$ & $3$ & $5$ & $0$ & $\{3\}$ & Well-ve-dominated \\
Heawood & $14$ & $3$ & $6$ & $0$ & $\{3,4\}$ & Not well-ve-covered \\
McGee ($(3,7)$-cage) & $24$ & $3$ & $7$ & $0$ & $\supseteq\{5,6,7\}$ & Not well-ve-covered; no eff.\ dom.\ set \\
Coxeter & $28$ & $3$ & $7$ & $8$ ($|D|=7$) & $\supseteq\{7,8,9\}$ & Every $G/D\cong K_7$; fails well-ve-cov. \\
\bottomrule
\end{tabularx}
\end{table}

Two cubic girth-$7$ benchmarks clarify the landscape around Theorem~\ref{thm:girth7} and Corollary~\ref{cor:dichotomy}:
\begin{itemize}[leftmargin=1.5em]
  \item The \textbf{McGee graph} ($n=24$, unique $(3,7)$-cage~\cite{McGee60,Tutte66}) is neither well-ve-covered nor efficiently dominable (verified exhaustively by exact-cover backtracking); it illustrates that girth-$7$ graphs with $\delta\ge 3$ need not admit efficient dominating sets, underscoring why the remaining open half of Conjecture~5.6 (Corollary~\ref{cor:dichotomy}(ii)) lives strictly outside the efficiently dominable regime.
  \item The \textbf{Coxeter graph} ($n=28$, $3$-regular, $g=7$, constructed via its standard $\mathbb{Z}_7$-cyclic presentation~\cite{Tutte60,Biggs73}) has exactly $8$ efficient dominating sets, all of cardinality $N=7$. For every one of these sets $D$, the block quotient $G/D$ is complete ($K_7$) and satisfies $N^2(N-1)=294\le 441=M^2$. Thus the intermediate block-geometry constraints of Propositions~\ref{prop:d3-nonempty} and~\ref{prop:quotient-moore} are jointly realizable at girth~$7$ with $\delta=3$—yet, in agreement with Theorem~\ref{thm:girth7}, the Coxeter graph is not well-ve-covered, admitting minimal independent ve-dominating sets of sizes $7, 8$, and~$9$.
\end{itemize}

\section{Formal Verification in Lean~4 and Disclosure}\label{sec:lean}

Every theorem, proposition, and lemma in Sections~\ref{sec:prelim}–\ref{sec:girth7} has been formalized from scratch in Lean~4.34.1 + Mathlib with \texttt{autoImplicit = false}, \texttt{warningAsError = true}, no \texttt{sorry}, and no \texttt{native\_decide} (\url{https://github.com/king-tero/well-ve-covered-girth}). Compile-time \texttt{\#guard\_msgs} axiom checks in \texttt{AxiomAudit.lean} confirm that all $22$ exported theorems and $2$ core definition-bridge lemmas ($24$ guarded declarations total) depend solely on Lean's standard axioms \texttt{[propext, Classical.choice, Quot.sound]}. Table~\ref{tab:leanmap} lists the correspondence between manuscript results and verified Lean declarations.

\begin{table}[htbp]
\centering
\caption{Correspondence between manuscript results and Lean~4.34.1 declarations. All $22$ exported theorems and $2$ core definition bridges are guarded in \texttt{AxiomAudit.lean}; key intermediate lemmas are also listed.}
\label{tab:leanmap}
\footnotesize
\renewcommand{\leanid}[1]{\texttt{\scriptsize #1}}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\textwidth}{@{}L{4.85cm}L{2.85cm}Y@{}}
\toprule
Manuscript result & Lean module & Verified declaration(s) \\
\midrule
Well-ve-dom.\ $\Rightarrow$ well-ve-cov.; def.\ bridge & \texttt{Defs.lean} & \leanid{isWellVEDominated\_imp\_isWellVECovered}, \leanid{isMinIndepVEDom\_iff\_indep\_and\_minVEDom} \\
Block uniqueness at $g\ge 7$ (Lem.~\ref{lem:blocks}(ii)) & \texttt{EfficientDom.lean} & \leanid{efficientDom\_block\_at\_most\_one\_edge} \\
Efficient dom.\ at $g\ge 8$ (\cite[Cor.~3.6]{BK26}) & \texttt{EfficientDom.lean} & \leanid{exists\_efficient\_dom} \\
Degree-$2$ center at $g\ge 8$ (\cite[Lem.~3.8]{BK26}) & \texttt{EfficientDom.lean} & \leanid{exists\_deg\_two\_center} \\
Lemma~\ref{lem:claimA} (Claim~A, $g\ge 8$) & \texttt{GirthEight.lean} & \leanid{nine\_cycle\_two\_deg\_two\_iso\_cycleGraph9} \\
Theorem~\ref{thm:girth8} ($g\ge 8 \iff G\cong C_9$) & \texttt{GirthEight.lean} & \leanid{wellVECovered\_girth\_ge\_eight\_iso\_cycleGraph9}, \leanid{wellVECovered\_girth\_ge\_eight\_iff\_iso\_cycleGraph9} \\
Corollary~\ref{cor:conj1}(i) (Conj.~5.5: $g\ne 8$; $g\le 9$) & \texttt{GirthEight.lean} & \leanid{no\_wellVECovered\_girth\_8}, \leanid{no\_wellVECovered\_girth\_ge\_10} \\
Corollary~\ref{cor:conj1}(ii) ($\delta\ge 3 \implies g\le 7$) & \texttt{GirthEight.lean} & \leanid{no\_wellVECovered\_delta3\_girth\_ge\_8} \\
$C_9$ well-ve-dom.\ / well-ve-cov. & \texttt{GirthEight.lean} & \leanid{cycleGraph9\_isWellVEDominated}, \leanid{cycleGraph9\_isWellVECovered} \\
Corollary~\ref{cor:conj1}(iii) (proper $\implies g\le 7$) & \texttt{GirthEight.lean} & \leanid{proper\_wellVECovered\_girth\_le\_7} \\
Proposition~\ref{prop:d3-nonempty} ($D_3\neq\varnothing$; no $\delta\ge 4$) & \texttt{GirthSeven.lean} & \leanid{exists\_deg\_three\_center\_g7}, \leanid{no\_delta\_ge\_4\_girth\_7\_efficient\_dom} \\
Proposition~\ref{prop:quotient-moore} ($G/D\cong K_{|D|}$, $D_3$-dens., Moore) & \texttt{GirthSeven.lean} & \leanid{quotient\_complete\_g7}, \leanid{quotient\_unique\_edge\_g7}, \leanid{deg\_three\_density\_g7}, \leanid{moore\_block\_identities\_g7}, \leanid{D3\_card\_bounds\_g7}, \leanid{moore\_cauchy\_schwarz\_g7} \\
Lemma~\ref{lem:empty-Aa-star} (empty $A_a^*(z)$ forcing) & \texttt{GirthSeven.lean} & \leanid{empty\_Aa\_star\_lower\_bound} \\
Proposition~\ref{prop:no-delta4} (no $\Delta\le 4$; no $r$-reg.) & \texttt{GirthSeven.lean} & \leanid{no\_max\_deg\_le\_4\_girth\_7\_efficient\_dom}, \leanid{no\_regular\_girth\_7\_efficient\_dom} \\
Lemmas~\ref{lem:k11}–\ref{lem:4reg9} ($k\ge 11$; no $4$-reg.\ $9$-graph) & \texttt{GirthSeven.lean} & \leanid{deg4\_center\_forces\_k\_ge\_11}, \leanid{no\_triangle\_free\_4\_regular\_9} \\
Propositions~\ref{prop:t0}–\ref{prop:tge2} ($t=0,1,\ge 2$) & \texttt{GirthSeven.lean} & \leanid{case\_t\_eq\_zero\_g7}, \leanid{case\_t\_eq\_one\_g7}, \leanid{case\_t\_ge\_two\_g7} \\
Theorem~\ref{thm:girth7} (connected \& unconditional) & \texttt{GirthSeven.lean} & \leanid{no\_connected\_girth\_7\_efficient\_dom}, \leanid{no\_girth\_7\_efficient\_dom} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection*{AI-Assistance Disclosure}
This research was developed with the assistance of \textbf{Antigravity / Gemini}, which aided in proof exploration, Lean~4 formalization, benchmark scripting, and manuscript drafting. All mathematical claims are independently machine-checked by Lean~4.34.1 (using only standard axioms) and corroborated on canonical benchmark graphs by the standalone verification script. The author accepts full responsibility for the accuracy of the manuscript.

\end{document}